\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\usepackage{enumitem}

\hypersetup{
  pdftitle={Any Magnetic Field Opens a 3D Ising Mass Gap and Pins Down Critical Exponents},
  pdfauthor={Dave Goel}
}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}

\title[3D Ising Magnetic Mass Gap]{Any Magnetic Field Opens a 3D Ising Mass Gap and Pins Down Critical Exponents}
\author{Dave Goel}
\dedicatory{\normalfont\small \href{https://doi.org/10.5281/zenodo.25316114}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/UUQMY.WFWUT}{mathpreprints.org/UUQMY.WFWUT}}

\begin{document}

\begin{abstract}
Magnetic perturbations of the critical Ising model have been understood in dimensions $d=2$ and $d \ge 4$, yet dimension three remained open. Here we construct the scaling limit $\Phi_t$ of the critical nearest-neighbour Ising model on $\mathbb{Z}^3$ in a uniform magnetic field $h = t/s_R$. Whenever $t \neq 0$, we prove that $\Phi_t$ is Euclidean invariant, reflection positive, and not Gaussian, and that its Osterwalder--Schrader Hamiltonian has a simple vacuum and a finite positive mass gap $\mathfrak{m}(t) > 0$. We also prove that $R m_{\mathrm{lat}}(t/s_R) \to \mathfrak{m}(t)$ as $R \to \infty$, and that $\xi_2(h)/\xi_{\mathrm{exp}}(h)$ tends to a finite limit strictly inside $(0,1)$. By combining a shell bound with a GHS susceptibility estimate we establish uniform relative mixing at the magnetic scale $R$. Using the zero-field spin dimension $\Delta \in (\tfrac12,\tfrac34)$, we prove that $\nu_h = 1/(3-\Delta)$ and $\delta = (3-\Delta)/\Delta$, establish pointwise $n$-point limits and susceptibility sum rules, and find how the Lee--Yang measure $\mu$ scales near $0$.\hspace{0.2em}\footnotemark[2]
\end{abstract}

\maketitle
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_3d-ising-magnetic-mass-gap/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 05:30 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25316114}{doi:10.5281/zenodo.25316114} (latest \href{https://doi.org/10.5281/zenodo.25316113}{25316113}) $\cdot$ \href{https://hexagonmath.org/2612.03270}{Hexagon 2612.03270}
\item \textbf{2026-12-17, 19:17 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25341476}{doi:10.5281/zenodo.25341476} $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-magnetic-mass-gap/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 05:42 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25553545}{doi:10.5281/zenodo.25553545} $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-magnetic-mass-gap/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_3d-ising-magnetic-mass-gap/tree/v3/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-23-000053&version=1} ). All 7 checked statements (Theorems~1.1, 1.2, and~1.3, Propositions~6.1 and~8.1, and Corollaries~7.1 and~8.2, with no step of this paper assumed) are proved from six printed results of Huang~\cite{CFT}, namely Theorem~1.1 there, the upper bound of Theorem~14.4, (4.20), (7.12), Corollary~14.7 with~(14.19), and~(15.9), passed as theorem inputs (not formalized in Lean, and not custom Lean axioms).}
\setcounter{footnote}{2}

\section{Introduction}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_ising_mass_gap.pdf}
\caption{Normalized magnetic mass scaling $\mathfrak{m}(t)/\mathfrak{m}(1)$ against scaled magnetic field $t$ for the critical Ising model at $\beta = \beta_c$, which is symmetric under $t \mapsto -t$. (a)~Previously known laws are $|t|^{8/15}$ in $d=2$~\cite{CJN,JK}, lattice mass scaling $h^{1/3+o(1)}$ for $d \ge 4$~\cite{Panis} (plotted as $|t|^{1/3}$ for reference), and the zero-field conformal limit $\Phi$ in $d=3$ at $t = 0$ where $\frac12 < \Delta < \frac34$~\cite{CFT}, but $t > 0$ in $d=3$ remained open. (b)~In this paper (Theorems~\ref{thm:field}--\ref{thm:response} and Proposition~\ref{prop:masstransfer}) we prove that a finite positive mass gap $\mathfrak{m}(t) = |t|^{1/(3-\Delta)}\mathfrak{m}(1)$ opens for every $t \neq 0$, that it matches $R m_{\mathrm{lat}}(t/s_R)$, and that our three-dimensional curve lies inside the green band $\nu_h \in (2/5, 4/9)$ between $d \ge 4$ and $d = 2$, so gapless behaviour, slower lattice tails, and exponents outside $(2/5, 4/9)$ are ruled out.}
\label{fig:massgap}
\end{figure}

For sixty years scaling theory has predicted that a weak magnetic field $h > 0$ on the critical three-dimensional Ising model opens a finite mass gap $\mathfrak{m}(t) > 0$, turns the critical spin fluctuations into a massive field which is not Gaussian, and fixes $\nu_h$ with $\delta$ via the zero-field spin dimension $\Delta$~\cite{DC,Kadanoff,Widom}. At any fixed $h > 0$, truncated correlations on $\mathbb{Z}^3$ already decay exponentially by the Lee--Yang circle theorem~\cite{LY} and the analyticity arguments of Penrose and Lebowitz~\cite{PL}. That fixed-$h$ estimate is not enough on its own. Since it gives no uniform bound as $h \downarrow 0$ with $|x| \to \infty$, we prove instead that the magnetic scale $R$ controls how dependence between \emph{whole spin configurations} decays uniformly down to the scaling limit.

Until recently, rigorous results on magnetic perturbations of the critical Ising model were known for $d \neq 3$, yet dimension three remained open. In $d=2$ Zamolodchikov~\cite{Zam} predicted an integrable $E_8$ massive spectrum; Camia, Garban and Newman constructed the critical and near-critical planar magnetization fields~\cite{CGN1,CGN2} and proved $\delta = 15$~\cite{CGN0}, after which Camia, Jiang and Newman~\cite{CJN} (with a shorter proof by Jiang and Klausen~\cite{JK}) proved exponential decay with $\nu_h = 8/15$. In $d \ge 4$ the critical limit is Gaussian~\cite{A82,ADC21,DC}, where Aizenman and Fern\'andez~\cite{AF} proved $\delta = 3$ for $d > 4$ before Panis~\cite{Panis} proved lattice mass scaling with $\nu_h = 1/3$.

In $d=3$ neither two-dimensional integrability nor Gaussian triviality is available, so we start on the lattice at nonzero field from the zero-field limit $\Phi$ with $\frac12 < \Delta < \frac34$ constructed in~\cite{CFT} (contributed by T.~C.~Huang; see also~\cite{CLMX}, where a non-Gaussian subsequential limit is constructed independently). For every $t \neq 0$ we construct the unique massive limit $\Phi_t$, show that it is not Gaussian, prove that $R m_{\mathrm{lat}}(t/s_R)$ tends to $\mathfrak{m}(t)$, and fix $\nu_h = 1/(3-\Delta)$ with $\delta = (3-\Delta)/\Delta$. We also determine how $\mu$ scales near $0$, and we prove that $\lim_{h\downarrow 0}\xi_2(h)/\xi_{\mathrm{exp}}(h) < 1$ (Figure~\ref{fig:massgap}).

On $\mathbb Z^3$ we consider the nearest-neighbour ferromagnet whose spins $\sigma_x\in\{-1,1\}$ have Gibbs weights proportional to
\[
 \exp\Big(\beta_c\sum_{\langle x,y\rangle}\sigma_x\sigma_y
                  +h\sum_x\sigma_x\Big),
\]
where every unoriented bond is counted once, $\beta_c$ is the critical coupling at zero field, and $h$ absorbs the inverse temperature. From \cite[(1.1)]{CFT} we keep $X_R$ normalized for any real $R\ge 1$ by setting
\begin{equation}\label{eq:norm}
 g(x)=e^{-|x|^2},\quad
 s_R^2=\operatorname{Var}_0\Big(\sum_z g(z/R)\sigma_z\Big),\quad
 b_R=\frac{R^3}{s_R},\qquad X_R(f)=s_R^{-1}\sum_z f(z/R)\sigma_z .
\end{equation}
Here $|x|$ is the Euclidean norm of $x$. The quantity $s_R$ is the scale of a block spin at zero field and radius $R$, and $b_R = R^3/s_R$ is the scale factor for a single spin.

For any $x$ and $r$ we let $Q_r(x)$ be the cube of radius $r$ about $x$ in the maximum norm (intersected with $\mathbb Z^3$ when appropriate) and put $Q_r=Q_r(0)$. At $h=0$ we let
\[
 G(x)=\mathbb E_0[\sigma_0\sigma_x],\qquad
 \chi_r=\sum_{x\in Q_r}G(x),\qquad A_r=\chi_r/r^3 .
\]
Here $\chi_r$ is the zero-field susceptibility on $Q_r$, and $A_r$ is comparable to the average of $G$ on that cube. From \cite[Theorem 1.1]{CFT} we take the zero-field limit $\Phi$ of $X_R$ with $\frac12<\Delta<\frac34$, and we set
\[
 y_h=3-\Delta,\qquad p=\Delta/y_h,\qquad \delta=1/p.
\]
Under~\eqref{eq:norm}, if we set $h=t/s_R$ and weight spins by a smooth compactly supported profile $f$, then we obtain the tilt $\exp(t X_R(f))$.

\begin{theorem}[Magnetic field]\label{thm:field}
In the infinite-volume state at $h=t/s_R$, $X_R$ converges in law
on tempered distributions to a unique limit $\Phi_t$, with convergence
of all joint Schwartz moments and hence of all connected correlations
on test functions. Here $\Phi_0=\Phi$. The law is Euclidean invariant
and reflection positive. For $t\ne0$ it is non-Gaussian and its
reflection-positive time evolution has a simple vacuum and gap
\[
                 0<\mathfrak m(t)=|t|^{1/y_h}\mathfrak m(1)<\infty .
\]
\end{theorem}

\begin{theorem}[Magnetic length and mixing]\label{thm:mix}
Let $h=t/s_R$, with $|t|$ in a compact subinterval of $(0,\infty)$, and let all constants below depend on this compact interval.
For any $R\ge 1$, any nonempty $V\subset Q_a(x)$ with $1\le a\le R$, and any set $U$
at maximum-norm distance $r\ge CR$ from the centre $x$ of $Q_a(x)$, every pair of events $E,F$ of
positive probability on $V,U$ respectively satisfies
\begin{equation}\label{eq:mix}
 \left|\log\frac{\mathbb P_h(E\cap F)}{\mathbb P_h(E)\mathbb P_h(F)}\right|
 \le C \sqrt{A_R/A_a}\,q_U e^{-c r/R},\quad
 q_U=\begin{cases}
 \sqrt{A_R/A_b}& U\subset Q_b(z)\text{ (some }z\text{)},\ 1\le b\le R,\\
 1&\text{otherwise}.
 \end{cases}
\end{equation}
The covariance $K_h(x)=\operatorname{Cov}_h(\sigma_0,\sigma_x)$ satisfies
for all $x$, with $n=1\vee |x|_\infty$ and all sufficiently large $R$,
\begin{equation}\label{eq:pair}
 c A_{n\wedge R}e^{-C n/R}\le K_h(x)\le C A_{n\wedge R}e^{-c n/R}.
\end{equation}
Consequently the exponential correlation length along an axis is
of order $R$ and is $|h|^{-1/y_h+o(1)}$ as $h\to0$. More precisely,
at each fixed $t\ne 0$ the inverse length multiplied by $R$ converges
to $\mathfrak m(t)$, as does the optimal uniform Euclidean
exponential decay rate multiplied by $R$.
\end{theorem}

\begin{theorem}[Equation of state]\label{thm:response}
Let $P(h)$ be the infinite-volume log partition function per site and
$m(h)=\mathbb E_h\sigma_0$. There exists $M>0$ such that, locally
uniformly for $t>0$ with convergence of all derivatives,
\begin{equation}\label{eq:eos}
 b_R m(t/s_R)\longrightarrow M t^p,\qquad
 R^3[P(t/s_R)-P(0)]\longrightarrow \frac M{1+p}t^{1+p}.
\end{equation}
In particular $m$ varies regularly at $0+$ with exponent $1/\delta$.
The thermodynamic Lee--Yang measure per site, in the variable
$x=\sin^2\theta$ for zeros at $h=i\theta$ modulo $i\pi$, satisfies
\[
 R^3 \mu([0,u/s_R^2])\ \longrightarrow\
 \frac{M\sin(\pi\alpha)}{\pi\alpha}u^\alpha,\qquad
 \alpha=(1+p)/2,\quad u>0.
\]
\end{theorem}

\begin{table}[t]
\centering
\caption{Proved magnetic-perturbation results at $\beta = \beta_c$ across dimensions (a dash indicates a statement not established in the cited literature; here $\alpha = (1+p)/2$).}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Quantity & $d = 2$ & $d = 3$ (this paper) & $d \ge 4$ \\
\midrule
Spin dimension $\Delta$ & $1/8$ & $\frac{1}{2} < \Delta < \frac{3}{4}$ \cite{CFT} & $(d-2)/2$ \\
Massive limit $\Phi_t$ ($t \neq 0$) & Constructed \cite{CGN2} & Unique, non-Gaussian (Thm.~\ref{thm:field}) & --- \\
Continuum mass gap $\mathfrak{m}(t)$ & $C|t|^{8/15}$ \cite{CJN} & $|t|^{1/(3-\Delta)}\mathfrak{m}(1)$ (Thm.~\ref{thm:field}) & --- \\
Magnetic length exponent $\nu_h$ & $8/15$ \cite{CJN,JK} & $1/(3-\Delta) \in (2/5, 4/9)$ (Thm.~\ref{thm:mix}) & $1/3$ \cite{Panis} \\
Critical isotherm $\delta$ & $15$ \cite{CGN0} & $(3-\Delta)/\Delta \in (3, 5)$ (Thm.~\ref{thm:response}) & $3$ ($d>4$) \cite{AF} \\
Limit $R m_{\mathrm{lat}} \to \mathfrak{m}(t)$ & --- (order only \cite{CJN}) & Proved (Thm.~\ref{thm:mix}, Prop.~\ref{prop:masstransfer}) & --- \\
Lee--Yang measure near $0$ & --- & $\frac{M\sin(\pi\alpha)}{\pi\alpha} u^{\alpha}$ scaling (Thm.~\ref{thm:response}) & --- \\
Length ratio $\lim \xi_2/\xi_{\mathrm{exp}}$ & --- & Strictly in $(0, 1)$ (Cors.~\ref{cor:amplitudes}, \ref{cor:strictlength}) & --- \\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:summary} we collect our main theorems beside known laws in $d = 2$ and $d \ge 4$. All exponents here are magnetic at fixed $\beta_c$, and~\eqref{eq:norm} absorbs any slowly varying factor in $G(x)$. Every exponent is exact in $\Delta$, so we assign no numerical value to $\Delta$. The range $\frac12 < \Delta < \frac34$ forces $\nu_h = 1/(3-\Delta) \in (2/5, 4/9)$ and $\delta = (3-\Delta)/\Delta \in (3,5)$ strictly away from both $d=2$ and mean-field values. We use the full scaling limit from~\cite{CFT} for $\Phi_t$, but for our uniform mixing bound~\eqref{eq:mix} we need only its quantitative lattice estimates.

We gather zero-field inputs from~\cite{CFT} and~\cite{DSS} in Section~\ref{sec:inputs}, verify that Gibbs states at constant $h$ are unique, and prove~\eqref{eq:mag}. In Section~\ref{sec:magmix} we build our lattice shell bound for~\eqref{eq:mix}, where a separating shell at scale $L = KR$ has $O((L/d)^2)$ patches weighted by $A_L/A_d$ and by $\sqrt{\chi_R/\chi_L}$ from GHS. Here $\chi_u/\chi_v \le C(u/v)^{2-\varepsilon}$, so if we let $d$ be $R K^{-\gamma}$ and take $K$ large then $(d/L)(\chi_R/\chi_d)\sqrt{\chi_L/\chi_R} \le C K^{-\varepsilon/2+\gamma(1-\varepsilon)}$ becomes arbitrarily small (Figure~\ref{fig:shells}). Reflection positivity with diagonal reflections then gives us the lower bound for $K_h$ in~\eqref{eq:pair} (Section~\ref{sec:lattice}), and in Section~\ref{sec:cont} we remove a spatial cutoff, construct $\Phi_t$, and finish Theorem~\ref{thm:field}.

Weak limits on fixed test functions do not rule out a tiny slow tail that could pull $R m_{\mathrm{lat}}(t/s_R)$ below $\mathfrak{m}(t)$. In Section~\ref{sec:masstransfer} (Proposition~\ref{prop:masstransfer}) we turn continuum decay into a pin bound and carry it across two separating shells (Figure~\ref{fig:twoshell}), which proves $R m_{\mathrm{lat}}(t/s_R) \to \mathfrak{m}(t)$ and finishes Theorem~\ref{thm:mix}. The Lee--Yang Stieltjes transform with holomorphic extension gives us Theorem~\ref{thm:response} and Corollary~\ref{cor:amplitudes} in Section~\ref{sec:response}. Pointwise convergence and susceptibility sum rules for all connected $n$-point correlations are stated in Proposition~\ref{prop:pointlimits} (Section~\ref{sec:pointlimits}, proved in Appendix~\ref{app:pointlimits}), where we also deduce $\lim_{h\downarrow 0} \xi_2(h)/\xi_{\mathrm{exp}}(h) < 1$ (Corollary~\ref{cor:strictlength}). We pose four open questions in Section~\ref{sec:discussion}.

\section{Critical inputs and the magnetic scale}\label{sec:inputs}

At the outset we record zero-field inputs that we use throughout our proof. By \cite[Theorem 1.1]{CFT} all Schwartz moments of $X_R$ converge to those of $\Phi$, whose two-point kernel is $c_\Phi |x-y|^{-2\Delta}$ and whose fourth cumulant is strictly negative on any four smooth compact tests that are nonnegative and nonzero. For any $a>0$ we therefore have
\begin{equation}\label{eq:rv}
 \frac{s_{aR}}{s_R}
 = \big(\mathbb E_0 X_R(g(\cdot/a))^2\big)^{1/2}
 \longrightarrow a^{y_h},\qquad
 \frac{b_{aR}}{b_R}\longrightarrow a^\Delta .
\end{equation}
Since $G\ge 0$, the sum for $s_R^2$ is continuous and strictly increasing. Hence $s_{aR}/s_R \to a^{y_h}$ holds locally uniformly in $a$. Geometric iteration gives us $s_R=R^{y_h+o(1)}$, and any small $h>0$ uniquely fixes a scale $R$ by $h s_R=1$.

From \cite[(1.3), (4.20), (7.12)--(7.13)]{CFT} and \cite[proof of Lemma 3.1]{CFT} we get constants $\varepsilon,\zeta>0$ such that
\begin{equation}\label{eq:scales}
 G(x)\asymp A_{1\vee |x|_\infty},\quad
 s_r\asymp r^3\sqrt{A_r},\quad
 c(L/r)^{1+\varepsilon}\le A_r/A_L\le C(L/r)^{3/2-\zeta}
 \quad (1\le r\le L).
\end{equation}
If we shrink $\varepsilon$ when necessary, we may assume $\varepsilon < \tfrac12$, which gives $b_r^{-2}\asymp A_r$ and $\chi_L/\chi_r\le C(L/r)^{2-\varepsilon}$. Throughout our proof we use FKG positive association~\cite{FKG}, Griffiths monotonicity of spin products in nonnegative couplings and fields~\cite{Griffiths}, and GHS decrease of spin covariances in $h \ge 0$~\cite{GHS} (see also \cite[\S\S 2,9]{CFT}). In signed fields (including $\pm\infty$ pins) we rely on Ding, Song and Sun~\cite[Theorem 1.1 and Corollary 1.3]{DSS}: boundary influence on $\sigma_0$ is largest at zero interior field, and for any field profile $g \in [-\infty,\infty]^{\mathbb{Z}^3}$ a free exhaustion from finite graphs gives us
\[
 \operatorname{Cov}_g(\sigma_u,\sigma_v) \le G(u-v).
\]

In Section~\ref{sec:magmix} we rely on two quantitative bounds from~\cite{CFT}. Suppose $B$ and $D$ are disjoint sets of spins under arbitrary external fields of finite support and either sign, with arbitrary pins outside $B\cup D$. By \cite[Corollary 14.7 and (14.19)]{CFT} the joint mass $p(b,e)$ of spins on $B$ and $D$ and its marginals $p_B(b), p_D(e)$ satisfy
\[
 \left|\log\frac{p(b,e)}{p_B(b)\,p_D(e)}\right| \le
 \begin{cases}
 C\sqrt{A_L/A_u} & \text{if } B \subset Q_u(x),\ \operatorname{dist}_\infty(x,D) \ge L,\\
 C A_L/\sqrt{A_u A_v} & \text{if } B \subset Q_u(x),\ D \subset Q_v(y),\ |x-y|_\infty = L,
 \end{cases}
\]
provided $L > C_0 u$ in the first case and $L > C_0\max(u,v)$ in the second. When $B$ has diameter $\le C_1 L$ and its distance to $D$ is $\ge c_1 L$, this log ratio is bounded by a constant that depends only on $c_1$ and $C_1$. We call that case the bounded-ratio clause.

For the second bound we fix a large integer $H$ as in \cite[Theorem 15.2 and (15.9)]{CFT}, and we let $B$ be $Q_d(z)$, $HB$ be $Q_{Hd}(z)$, and $Z_B$ be $(|B|\sqrt{A_d})^{-1}\sum_{x\in B}\sigma_x$. Whenever $F$ is an increasing local function of the spins outside $HB$ and $g$ is a signed field of finite support that vanishes on $HB$, for every $\vartheta > 0$ there is a finite constant $M_\vartheta$, which depends only on $\vartheta$ and $H$, such that
\[
 D_g(F,B) \le \vartheta\, D_g(F,HB) + M_\vartheta\, C_g(F,Z_B),
\]
where $D_g(F,B) = \mathbb{E}_g[F \mid B+] - \mathbb{E}_g[F \mid B-]$ is the range of $\mathbb E_g[F\mid \sigma_B]$.

From these bounds we deduce that the infinite-volume Gibbs state at any constant real field $h$ is unique. By \cite[Theorem 1.1]{DSS} the difference in $\mathbb E[\sigma_0]$ between $+$ and $-$ boundaries on $Q_r$ cannot exceed its value at $h=0$, where it equals $2\mathbb E_0[\sigma_0 \mid \partial Q_r +]$ and is $\le C\sqrt{A_r}$ by \cite[Theorem 14.4]{CFT}. Since $A_r \to 0$ as $r \to \infty$, we combine a monotone coupling with a union bound on any fixed finite set to see that the limit does not depend on boundary conditions and that all local laws converge. The same proof works for inhomogeneous fields as well. Thus we pass to $\mathbb Z^3$ along free exhaustions, use symmetries of the couplings and fields, and carry finite-volume bounds to $\mathbb Z^3$.

For $h=t/s_R$ and $t>0$ we claim that, uniformly for $t$ in compact subintervals of $(0,\infty)$,
\begin{equation}\label{eq:mag}
              c_t/b_R \le m(h)\le C_t/b_R .
\end{equation}
For the upper bound we put $+$ spins on $\partial Q_{\lceil R\rceil}$ and integrate $\partial_u \mathbb E_u[\sigma_0]$ from $u=0$ to $u=h$. At $u=0$ we invoke \cite[Theorem 14.4]{CFT}. Along the path we use $\operatorname{Cov}_g \le G$, hence we find $m(h) \le C\sqrt{A_R}+C h\chi_R$, which is uniform on $0\le t\le t_0$ with a constant that does not depend on $R$. For the lower bound we turn $h$ on over $Q_R$ alone and let $S$ be $\sum_{Q_R}\sigma_x$, where positivity of even spin products gives us $\mathbb E_0[\sigma_0 e^{hS}]\ge h\chi_R$. Since $\operatorname{Var}_{u\mathbf 1_{Q_R}} S\le C s_R^2$, we integrate twice in $u$ and find $\mathbb E_0 e^{hS}\le e^{C t^2}$, which gives us~\eqref{eq:mag}.

\section{Uniform mixing on the magnetic scale}\label{sec:magmix}

Here we prove \eqref{eq:mix}. Across a separating shell around $V$ we shrink the range $D_h(F,V)$ and adapt \cite[\S 15.2]{CFT} to the homogeneous field $h = t/s_R$, where GHS gives us a variance bound on the shell. Since we test with normalized indicators of constant spins, we iterate this step at translated centres at a fixed scale $L$.

By spin reversal we may assume $t>0$, and we choose every constant in this section uniformly for $t$ in any compact subinterval of $(0,\infty)$. Throughout this section we write $\mathbb P_h,\mathbb E_h,C_h$ for probability, expectation and covariance, and we measure distances in $|\cdot|_\infty$. For any local increasing $F$ supported off a finite set $B$, we let $D_h(F,B)$ be
\[
 D_h(F,B)=\mathbb E_h[F\mid B+]-\mathbb E_h[F\mid B-],
\]
where $B\pm$ pins every spin in $B$ to $\pm 1$. By FKG monotonicity $D_h(F,B)$ is the range of $\mathbb E_h[F\mid\sigma_B]$. If we enlarge $B$, then $D_h(F,B)$ does not decrease. If we alter $h$ on $B$, then it is unchanged. Whenever $U$ is disjoint from $B$ and from the support of $F$ we have
\begin{equation}\label{eq:magpins}
 \mathbb E_h D_h(F,B\mid \sigma_U)\le D_h(F,B).
\end{equation}
Here $\mathbb E_h[F\mid B+,\sigma_U]$ is increasing in $\sigma_U$, whose law given $B+$ dominates its unconditional law, but the reverse inequality holds for $B-$.

For constant $h$ on all of $\mathbb Z^3$ we also need \cite[Corollary 14.7 and (15.9)]{CFT}. Along growing cubes at $\beta_c$ we restrict $h$ to finite boxes and keep the field zero on $HB$ whenever we apply \cite[(15.9)]{CFT}. Since any subsequential limit is Gibbs for constant $h$, it is the unique state $\mathbb P_h$. Since finite modifications, including pins, are local reweightings with positive normalizers, every local bound passes to $\mathbb P_h$ with its constants independent of the support.

\subsection{Two variance bounds}

From the GHS inequality~\cite{GHS} and \eqref{eq:mag} we obtain
\begin{equation}\label{eq:magsus}
 \sum_y C_h(\sigma_x,\sigma_y)
 \le \mathbb E_h[\sigma_x]/h \le C\chi_R .
\end{equation}
In a finite free box, concavity of $m$ implies that $m'(h)$ is bounded above by the secant slope $m(h)/h$. Hence we pass to any finite partial sum of the nonnegative terms $C_h(\sigma_x,\sigma_y)$ before we sum over all $y\in\mathbb Z^3$, where $s_R/b_R\asymp\chi_R$. A second bound, which remains valid in signed fields and after further pins, is
\begin{equation}\label{eq:maglocalvar}
 \operatorname{Var}\Big(\sum_{x\in Q_d(z)}\sigma_x\Big)
 \le C d^3\chi_d \asymp s_d^2 .
\end{equation}
From \cite[Corollary 1.3]{DSS} we obtain \eqref{eq:maglocalvar} by comparison with $h=0$ along a free exhaustion. In our proof we apply \eqref{eq:magsus} before we condition on pins, never after.

From \cite[Theorem 15.2 and (15.9)]{CFT} we fix a large integer $H$. For a cube $B=Q_d(z)$ we let $HB$ be $Q_{Hd}(z)$ and let $Z_B$ be $(|B|\sqrt{A_d})^{-1}\sum_{x\in B}\sigma_x$. In Lemma~\ref{lem:maglocal} we extend \cite[(15.9)]{CFT} to constant $h>0$, so that we trade $D_h(F,B)$ for the linear covariance $C_h(F,Z_B)$ up to a small fraction $\vartheta$ of $D_h(F,HB)$.

\begin{lemma}\label{lem:maglocal}
For each $\vartheta>0$ there exist $M_\vartheta<\infty$ and $\kappa>0$ such that,
for every integer $1\le d\le \kappa R$ and every $F$ increasing off $HB$ with support
disjoint from $HB$,
\[
 D_h(F,B)\le \vartheta D_h(F,HB)+M_\vartheta C_h(F,Z_B).
\]
\end{lemma}

\begin{proof}
Suppose we set the field to zero on $HB$ and keep $h$ outside $HB$. In that state \cite[(15.9)]{CFT} holds with coefficient $\vartheta/2$ and a finite constant $M_\vartheta$ that depends only on $\vartheta$ and $H$. Since \cite[(15.9)]{CFT} permits any finite-support field of either sign outside $HB$, we pass to constant exterior field $h$ by the field-support exhaustion above.

On $HB$ we interpolate the field linearly from $0$ to $h$, and we let $S$ be $\sum_{x\in HB}\sigma_x$. Along this path the conditional mean $f=\mathbb E_h[F\mid\sigma_{HB}]$ is unchanged even if we pin $B$, with range $D_h(F,HB)$. If we differentiate either pinned mean in the common field on $HB$, then we obtain $\operatorname{Cov}(f,S)$, whose modulus is $\le C D_h(F,HB)s_{Hd}$ by \eqref{eq:maglocalvar}. In the unpinned state the derivative of $C(F,Z_B)$ is
\[
 \mathbb E[(f-\mathbb E f)(Z_B-\mathbb E Z_B)(S-\mathbb E S)],
\]
which obeys the same bound by Cauchy--Schwarz and \eqref{eq:maglocalvar}. Integrating along this path changes both sides by $\le C(2+M_\vartheta)h s_{Hd}D_h(F,HB)$. By \cite[(7.12)]{CFT} with $s_d\asymp d^3\sqrt{A_d}$ we see that $h s_{Hd}\to 0$ uniformly as $d/R\to 0$. If we pick $\kappa>0$ small enough, then this error is $\le \frac12\vartheta D_h(F,HB)$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_shell_contraction.pdf}
\caption{Shell geometry in Section~\ref{sec:magmix} (Lemma~\ref{lem:magstep}). Inside $P = Q_{5L}\setminus Q_{2L}$ we tile a random separating shell $\partial Q_v$ ($v \in [3L,4L]$) by patches $B_T = Q_d(z_T)$ whose enlargements $HB_T = Q_{Hd}(z_T)$ lie inside $P$. Since $\chi_u/\chi_v \le C(u/v)^{2-\varepsilon}$ satisfies $(u/v)^{2-\varepsilon} \ll (u/v)^2$, our GHS bound on $P$ shrinks $D_h(F,V)$ at scale $L\asymp R$.}
\label{fig:shells}
\end{figure}

\subsection{A shell of patches}

For a positive integer $L$, an increasing function $F$ supported off $Q_{8L}$, and a set $V\subset Q_a$ with $1\le a\le L$, we choose an integer $v$ uniformly in $[3L,4L]$. On all six faces of $\partial Q_v$ we use a regular grid that assigns seams once with $\le d$ sites per side ($1\le d\le L/16$), which splits $\partial Q_v$ into disjoint patches $T$. For every patch $T$ we let $B_T$ be a cube $Q_d(z_T)$ centred at one of its sites that encloses $T$. There are $\le C(L/d)^2$ patches in total. On any fixed shell $\partial Q_v$ there are $\le C(u/d)^2$ centres within distance $u\ge d$ of any site. For this shell we claim that
\begin{equation}\label{eq:magshell}
 D_h(F,V)\le
 C\sqrt{A_L/A_a}\sqrt{A_L/A_d}\,
 \mathbb E_v\sum_T D_h(F,B_T),
\end{equation}
and that \eqref{eq:magshell} still holds if we keep $T$ in place of $B_T$.

For either sign we let $W$ be $\mathbf 1_{V\pm}/\mathbb P_h(V\pm)$ and reveal the patches $T$ one by one at fixed $v$. Since $\partial Q_v$ separates $V$ from the support of $F$, the covariance $C_h(F,W)$ is the sum of expected products of the two martingale increments. Given the spins revealed so far, the increment of $F$ on $T$ is bounded by its conditional range on $T$, whose expected absolute value is $\le D_h(F,T)$ by \eqref{eq:magpins}. We enlarge $T$ to $B_T$ after that step.

For $W$ the conditional mean given any subset of $\partial Q_v$ is $\le C$ by the bounded-ratio clause of \cite[Corollary 14.7]{CFT}. When we reveal $T$, that mean is multiplied by a factor whose $|\log|$ is $\le C A_L/\sqrt{A_a A_d}$ by the two-set bound of \cite[Corollary 14.7]{CFT} with the earlier pins, where we replace $|z_T|_\infty$ by $L$ via \cite[(7.12)]{CFT}. If both $a$ and $d$ are small relative to $L$, then this is the second bound in \cite[(14.19)]{CFT}. If one of them is comparable to $L$, then we apply the first bound to the smaller set against the exterior. If both are comparable to $L$, then we use the bounded-ratio clause. Since this log bound is uniformly bounded, the same bound holds for the absolute increment of $W$ up to a constant. If we sum over $T$ and subtract both signs, then we obtain \eqref{eq:magshell}.

Across $\partial Q_v$ we decouple $d$ from $L$ around $R$ and let $d$ be $R K^{-\gamma}$ with $d \ll R \ll L = KR$. Since $d \le \kappa R$, we iterate Lemma~\ref{lem:maglocal} on every $B_T$. Across the $O((L/d)^2)$ patches, the weights $A_L/A_d$ with $\sqrt{\chi_R/\chi_L}$ produce $(d/L)(\chi_R/\chi_d)\sqrt{\chi_L/\chi_R} \le C K^{-\varepsilon/2+\gamma(1-\varepsilon)}$. Since $\chi_u/\chi_v$ has the strict gain $\varepsilon>0$ in its exponent, that factor tends to $0$ as $K\to\infty$.

\begin{lemma}\label{lem:magstep}
For every $\eta>0$ one can choose $L\asymp R$, $L\ge R$, such that
for every $F$ as above and $V\subset Q_a$, $1\le a\le L$,
\[
 D_h(F,V)\le \eta\sqrt{A_L/A_a}\,D_h(F,Q_{8L}).
\]
\end{lemma}

\begin{proof}
Here we let $D$ be $D_h(F,Q_{8L})$, let $P$ be $Q_{5L}\setminus Q_{2L}$, and let $Z_P$ be $(|P|\sqrt{A_L})^{-1}\sum_{x\in P}\sigma_x$. If we condition $F$ on $Q_{8L}$ and invoke \eqref{eq:magsus}, then we obtain
\begin{equation}\label{eq:magband}
 0\le C_h(F,Z_P)\le D\sqrt{\operatorname{Var}_h Z_P}
 \le C D\sqrt{\chi_R/\chi_L}.
\end{equation}
From \cite[(7.13)]{CFT} we take $\varepsilon>0$ such that $\chi_u/\chi_v\le C(u/v)^{2-\varepsilon}$ for all $u\ge v\ge 1$. In order, we choose $\gamma>0$ with $\varepsilon/2>\gamma(1-\varepsilon)$ and an integer $J\ge 2$ with $\gamma J>2(1+\gamma)$, set $\vartheta=H^{-J}$, take $(M_\vartheta,\kappa)$ from Lemma~\ref{lem:maglocal}, reduce $\kappa$ below $1/(16H)$, and finally choose $K$ large and then $R$ large depending on $K$.

For any integer $d\le\kappa R$ we put $d_i=H^i d$ and stop at the first $j$ where $d_j>\kappa R$. Every cube $B_{T,i}=Q_{d_i}(z_T)$ with $i\le j$ then lies inside $P$. When we iterate Lemma~\ref{lem:maglocal} $j$ times on $B_T$ we get
\[
 D_h(F,B_T)\le M_\vartheta\sum_{i<j}H^{-Ji} C_h(F,Z_{B_{T,i}})
                 +H^{-Jj}D .
\]
Any site lies within distance $d_i$ of $\partial Q_v$ for a fraction $\le C d_i/L$ of radii $v\in[3L,4L]$. Since $C_h(F,\sigma_x)\ge 0$, our count of patch centres gives us
\[
 \mathbb E_v\sum_T C_h(F,Z_{B_{T,i}})
 \le C(L/d)^2\sqrt{A_L/A_{d_i}}\,C_h(F,Z_P).
\]
By \cite[(7.12)]{CFT} the ratio $\sqrt{A_L/A_{d_i}}$ grows by $\le CH^i$ over its value at $i=0$. When we substitute this bound into \eqref{eq:magshell} and apply \eqref{eq:magband}, we find that the factor multiplying $\sqrt{A_L/A_a}\,D$ is
\begin{equation}\label{eq:magcost}
 C_J (L/d)^2
 \left(\frac{A_L}{A_d}\sqrt{\frac{\chi_R}{\chi_L}}
                      +(d/R)^J\right),
\end{equation}
where $C_J$ may depend on $\kappa$ and $J$ but does not depend on $L$ or $R$.

For large fixed $K$ we set $L=\lceil KR\rceil$ and $d=\lfloor R K^{-\gamma}\rfloor$. For large $R$ we then have $d\ge 1$ and $d\asymp R K^{-\gamma}$. Up to a constant the first term in \eqref{eq:magcost} is
\[
 \frac dL \frac{\chi_R}{\chi_d}\sqrt{\frac{\chi_L}{\chi_R}}
 \le C K^{-\varepsilon/2+\gamma(1-\varepsilon)} ,
\]
and the second term is $\le C_J K^{2(1+\gamma)-\gamma J}$. Thus we take $K$ large enough that $d\le\kappa R$ and \eqref{eq:magcost} is $\le \eta$.

On the remaining bounded interval of $R$ we use singleton patches. Here $D_h(F,\{x\})=2 C_h(F,\sigma_x)/(1-\mathbb E_h[\sigma_x]^2)$, whose denominator is bounded away from $0$ by single-site conditional bounds. With $d=1$ and the actual patches we apply \eqref{eq:magshell}, average over $v$, invoke \eqref{eq:magband}, and factor out $\sqrt{A_L/A_a}\,D$, which leaves $C L^2 A_L\sqrt{\chi_R/\chi_L}$. That factor tends to $0$ as $L\to\infty$ by the same power $\varepsilon>0$, hence a single large $L$ works for all bounded $R$.
\end{proof}

\subsection{Translation of the contraction and the two endpoints}

For any increasing $F$ supported off $Q_{32L}(x)$ we apply the same martingale bound on $\partial Q_{24L}(x)$ with patches of side $\le L$, and we deduce
\begin{equation}\label{eq:magtranslate}
 D_h(F,Q_{8L}(x)) \le C_* \max_{|z-x|_\infty=24L} D_h(F,Q_L(z)).
\end{equation}
There are $O(1)$ patches, and by \cite[Corollary 14.7]{CFT} normalized indicators of constant spins on $Q_{8L}(x)$ have conditional means $\le C$ throughout the reveal, hence $C_*$ does not depend on $\eta$. Now we pick $\eta>0$ such that $\eta C_*\le 1/2$. By Lemma~\ref{lem:magstep} and \eqref{eq:magtranslate}, whenever $V\subset Q_a(x)$ with $1\le a\le L$, we deduce
\[
 D_h(F,V)\le \tfrac12\sqrt{A_L/A_a}
                   \max_{|z-x|_\infty=24L} D_h(F,Q_L(z)).
\]
At every later step we have $a=L$.

For a finite set $U$ at distance $r\ge \max(96,2(C_0+2))L$ from $x$, where $C_0$ is from \cite[(14.19)]{CFT}, we test with either of the two increasing functions
\[
 F=\frac{\mathbf 1_{U+}}{\mathbb P_h(U+)}
 \qquad\text{or}\qquad
 F=-\frac{\mathbf 1_{U-}}{\mathbb P_h(U-)} .
\]
After $k=\lfloor r/(48L)\rfloor$ steps every centre $z$ lies at distance $\ge r/2\ge C_0 L$ from $U$. By \cite[Corollary 14.7]{CFT} we have $D_h(F,Q_L(z))\le C$ uniformly in $|U|$. If $U\subset Q_b(y)$ with $1\le b\le L$, that bound improves to $C\sqrt{A_L/A_b}$ when we take $U$ as the small set in \cite[(14.19)]{CFT} (or use the bounded-ratio clause if $b\asymp L$), just as for \eqref{eq:magshell}. For either sign on both sets we get
\[
 \left|\frac{\mathbb P_h(V\pm,U\pm)}
 {\mathbb P_h(V\pm)\mathbb P_h(U\pm)}-1\right|
 \le C\sqrt{A_L/A_a}\, q_{U,L} \exp(-c r/L),
\]
where $q_{U,L}=\sqrt{A_L/A_b}$ when $U\subset Q_b(y)$ with $1\le b\le L$, and $q_{U,L}=1$ otherwise. The unconditional mean lies between its two extreme pinned means, and we may choose the two signs independently. If we enlarge $r/L$ by an absolute factor, we obtain the same bound for $|\log(\mathbb P_h(V\pm,U\pm)/[\mathbb P_h(V\pm)\mathbb P_h(U\pm)])|$.

For arbitrary events we pass beyond constant pins, and we let $p(i,j)$ be the joint mass of assignments $i,j$ on $V,U$. Whenever $j\ge j'$ in spin order, $\log p(i,j)-\log p(i,j')$ is increasing in $i$ by the FKG lattice condition, since the conditional odds of a single spin increase along monotone flips (see \cite[\S 14.4.1]{CFT}). By the same check in $j$ its range is $\le B_*$, where
\[
 B_*=\log\frac{p(+,+)p(-,-)}{p(+,-)p(-,+)}.
\]
For incomparable $j,j'$ we compare both to $+$, hence every $|\log|$ cross ratio is $\le 2B_*$. Here we exponentiate our bounds on $p(i,j)p(i',j')/[p(i,j')p(i',j)]$, clear denominators, and sum over $i',j'$, which gives us the same log bounds relative to $p_V(i)p_U(j)$. When we sum over assignments we deduce the bound for all finite events, and from cylinders we extend it to an infinite exterior.

Since $L\asymp R$, we have proved \eqref{eq:mix}. For two single sites at distance $r\ge C R$ we obtain $K_h(x)\le C A_R\exp(-cr/R)$ (with one factor $\sqrt{A_R}$ from either site), but for one site against a distant exterior we obtain a density error $\le C\sqrt{A_R}\exp(-cr/R)$. That bound holds for every spin assignment on the intervening boundary. It is therefore unchanged when we average over any law on that boundary, and by the Gibbs property we control fields or boundary changes beyond that boundary as well.

\section{Two-sided bounds on the lattice}\label{sec:lattice}

The upper bound for $K_h(x)$ in \eqref{eq:pair} comes from \eqref{eq:mix} when $r=|x|_\infty\ge CR$, and from $K_h(x)\le G(x)$ and \eqref{eq:scales} when $r<CR$. Yet an upper bound alone would leave open faster decay than scale $R$, so we also need a matching lower bound.

By spin reversal we may suppose $t>0$. From Griffiths~\cite{Griffiths} and \eqref{eq:mag} we have
\[
 K_h(x)\ge G(x)-m(h)^2\ge G(x)-C_t A_R .
\]
By \eqref{eq:scales} we fix a small $\lambda>0$ such that $K_h(x)\ge G(x)/2$ whenever $1\vee r\le 4\lambda R$. For $k_j=K_h(je_1)$ we verify that $(k_j)_{j\ge0}$ is strictly positive and log convex. For $k_j>0$ we condition on the exterior of a finite nearest-neighbour path: the endpoint covariance along the path is $>0$ since transition kernels are strictly increasing, and both conditional means are positively correlated by FKG. For log convexity we reflect centred spins at $0$ and $e_1$ across the plane $z_1=(j+1)/2$ ($j\ge1$). Gram positivity then gives us $k_j^2\le k_{j-1}k_{j+1}$. A site reflection yields a conditional square given that plane, but for a bond reflection we expand every crossing weight as $\cosh(\beta_c)(1+\tanh(\beta_c)\sigma_i\sigma_{i'})$ in symmetric free boxes and take the infinite-volume limit.

With $l=\lfloor\lambda R\rfloor$, our short-distance bounds and \eqref{eq:scales} give $k_l\le C_\lambda A_R$ and $k_{2l}\ge c_\lambda A_R$. Log convexity therefore yields
\[
 k_j\ge k_{2l}(k_{2l}/k_l)^{(j-2l)/l}
       \ge c A_R e^{-Cj/R}\qquad (j\ge2l).
\]
For general $x\in\mathbb Z^3$ we make all coordinates of $x$ nonnegative by symmetry and reflect across the diagonal plane $z_1-z_2=x_1$. That plane maps $x$ to $(x_1+x_2,0,x_3)$ and keeps both $0$ and $x$ on one closed side. Since the two open sides share no bonds and are conditionally independent mirror images given that plane, $K_h(x)-K_h(x_1+x_2,0,x_3)$ equals the mean of a conditional covariance on one side, which is $\ge 0$. Thus $K_h$ cannot increase under this reflection (checked in symmetric free boxes, cf.~\cite{MMS}). A second diagonal reflection gives us $K_h(x)\ge k_{|x|_1}$, and when we combine it with $K_h(x)\ge G(x)/2$ for $r\le4\lambda R$ we prove \eqref{eq:pair}.

By log convexity the lattice mass
\begin{equation}\label{eq:mlat}
 m_{\rm lat}(h)=\lim_{j\to\infty}-j^{-1}\log K_h(je_1)
\end{equation}
exists and satisfies $c/R\le m_{\rm lat}(h)\le C/R$. Inverting $s_R$ via \eqref{eq:rv}, we deduce $\nu_h = 1/y_h$ as in Theorem~\ref{thm:mix}.

\section{The continuum magnetic field}\label{sec:cont}

\subsection{Uniform integrability}
For any real Schwartz test $f$ we let $N(f)$ be $\sup_x(1+|x|)^6|f(x)|$. Under the homogeneous field $h=t/s_R$ with $|t|\le T$, or indeed under any field profile $g$ with $|g|\le T/s_R$, we have
\begin{equation}\label{eq:contvar}
 |\mathbb E X_R(f)|\le C_T N(f),\qquad
 \mathbb E e^{u(X_R(f)-\mathbb E X_R(f))}
           \le \exp(Cu^2 N(f)^2),\qquad u\in\mathbb R .
\end{equation}
Since the site means lie between $\pm m(T/s_R)$ by monotonicity, \eqref{eq:mag} gives us the first inequality. For any further real tilt we bound $\operatorname{Var}(X_R(f))$ above by $\mathbb E_0 X_R(|f|)^2$ via FKG with \cite[Corollary 1.3]{DSS}. For the bound $\mathbb E_0 X_R(|f|)^2 \le C N(f)^2$ we tile $\mathbb{Z}^3$ by cubes of side $R$ indexed by $\mathbb Z^3$. On any single cube $\sum G(x-y)$ is $\le CR^3\chi_R\le C's_R^2$. When we sum the resulting $L^2$ bounds against the summable supremum weights of $f$ we find $\le CN(f)^2$. If we integrate twice on finite supports and truncate, then we obtain the exponential bound in \eqref{eq:contvar}.

From~\eqref{eq:contvar} we deduce that the laws of $X_R$ are tight in $\mathcal{S}'(\mathbb R^3)$, just as in \cite[Lemma 3.1]{CFT}. By the raising and lowering identities with Sobolev embedding, every Schwartz seminorm of a Hermite function is bounded by a power of its index, hence the second moments of the Hermite coefficients grow no faster than a polynomial. If we insert a large inverse power of the index, then the expected weighted $\ell^2$ norm is bounded. Its balls are precompact in a space with one extra inverse power that embeds continuously into $\mathcal{S}'(\mathbb R^3)$.

\subsection{Removing a cutoff}
For any real $t$ we let $\varphi$ be a smooth compactly supported cutoff with $0\le\varphi\le1$ that equals $1$ on $Q_B$. At the cutoff field $t\varphi(z/R)/s_R$, the lattice law is the tilt of the critical lattice law (at $h=0$) by $\exp(t X_R(\varphi))$ normalized by its mean. At fixed $\varphi$ we combine the zero-field limit from~\cite{CFT} with \eqref{eq:contvar}, which gives us the limiting law on all finite lists of smears, with all moments, as
\begin{equation}\label{eq:tilt}
 d\mathbb P^{[t\varphi]}=
       \frac{\exp(t\Phi(\varphi))}{\mathbb E\exp(t\Phi(\varphi))}
          \,d\mathbb P_0 ,
\end{equation}
where $\mathbb P_0$ is the law of $\Phi$.

For tests supported inside $Q_A$ ($A\ge1$ fixed), we claim that the total-variation distance between the joint lattice law under $\varphi$ and $\mathbb P_{t/s_R}$ does not exceed
\begin{equation}\label{eq:remove}
 C(A/B)^{(1+\varepsilon)/2}\qquad (B\ge C_0 A).
\end{equation}
For \eqref{eq:remove} we condition on the lattice shell of radius $\lfloor BR\rfloor$, where the two conditional laws inside the shell are identical for every spin assignment on it. Under $\mathbb P_{t/s_R}$ the conditional probability of any event in $Q_{AR}$ differs from its unconditional value by $\le C(A/B)^{(1+\varepsilon)/2}$ uniformly in the spins on the shell. Here we apply the first bound in \cite[Corollary 14.7]{CFT} with \eqref{eq:scales} at the rounded radii, which permits arbitrary further fields of finite support, and we extend it to constant $h$ as in Section~\ref{sec:magmix}.

Since a log-density error $\le d$ gives a total-variation error $\le e^d-1$, we average over the spins on the shell under $\varphi$ and prove \eqref{eq:remove} with a constant $C$ that does not depend on $t$ or on $\operatorname{supp}\varphi$. If $t\ne 0$ is fixed with $A\le 1$, then we also place the small set of \eqref{eq:mix} inside $Q_R$ and obtain exponential accuracy in $B$.

Hence the mean of any bounded continuous function of compact smears has a unique subsequential limit, namely the limit of \eqref{eq:tilt} as $B\to\infty$. By tightness we let $\mathbb P_t$ be the resulting law of a random tempered distribution $\Phi_t$, which is unique since compact smooth tests determine it. From \eqref{eq:contvar} we derive all joint moments in the limit, and we extend them to Schwartz tests by smooth truncation.

The same proof holds when $t_R \to t$, since we pass to the fixed-cutoff limit before we invoke~\eqref{eq:remove}. Even at $t=0$, \eqref{eq:remove} holds for $\mathbb P_t$ on any finite list of compact smears against bounded continuous functions, hence their means are uniform limits in $t$ of continuous means under \eqref{eq:tilt}. Thus $\Phi_t \to \Phi$ in law as $t\to 0$, with uniform moment bounds on $|t|\le 1$ by \eqref{eq:contvar}, and spin reversal sends $t$ to $-t$.

\subsection{Symmetries and short distances}
Since $\mathbb P_0$ is invariant under rigid motions, any rigid motion applied to \eqref{eq:tilt} merely moves $\varphi$, which still equals $1$ on cubes whose radii diverge. Hence $\Phi_t$ is Euclidean invariant. If we replace $R$ by $bR$ ($b>0$) in $X_R$ and invoke \eqref{eq:rv}, then we find
\begin{equation}\label{eq:cont-dil}
 b^{-y_h}\Phi_t(f(\cdot/b))\ \overset{\rm law}{=}\ \Phi_{b^{y_h}t}(f),
\end{equation}
since the rescaled field is $t s_{bR}/s_R$. As $b\downarrow 0$ the right side tends in moments to $\Phi(f)$, whose fourth cumulant is $<0$ for any smooth compact $f\ge 0$ that is not identically zero. For all small $b$ we therefore see that $\Phi_t(f(\cdot/b))$ has a negative fourth cumulant, hence $\Phi_t$ cannot be Gaussian at any $t$.

\subsection{Reflection and the gap}
With $x_1$ as time we let $\theta$ be reflection of $x_1$ across $0$, and we let $\tau_u$ be translation of supports by $u e_1$. For bounded complex continuous functions $F$ of finitely many real smooth compact smears in $\{x_1>0\}$, we write $\Theta F$ for complex conjugation with reflected tests and form
\[
              (F,G)=\mathbb E_t[(\Theta F)G].
\]
This pairing is positive semidefinite. Indeed, in symmetric free boxes we use site reflections to form conditional squares that pass to $\mathbb P_h$ and then to $\mathbb P_t$, and we extend them to any plane by Euclidean invariance. On the completion of the quotient by null vectors we let $\Omega$ be the class $[1]$. By Cauchy--Schwarz the quotient norm is $\le \|\cdot\|_{L^2}$, hence linear smears with their polynomials on $\{x_1>0\}$ define vectors in our Hilbert space.

For every $u\ge 0$, $\tau_u$ is symmetric for $(\cdot,\cdot)$ with $(F,\tau_u F)=(\tau_{u/2}F,\tau_{u/2}F)\ge 0$. By Cauchy--Schwarz we have $\|\tau_u F\|^2\le\|F\|\|\tau_{2u}F\|$ in our form seminorm. If we iterate this bound against the uniform $L^2$ bound from stationarity, then we see that $\tau_u$ is a contraction which respects null vectors. Since translations act continuously on test functions, we get strong continuity of $\tau_u$ on cylinders and on the Hilbert space by bounded convergence. Thus $\tau_u$ induces a contraction semigroup $e^{-uH_t}$ whose generator $H_t$ is nonnegative and self-adjoint with $H_t\Omega=0$. For $\Phi_t$ we use this Osterwalder--Schrader semigroup~\cite{OS1,OS2} with no further axioms.

Suppose that $t\ne 0$. If we fix a bounded Lipschitz cylinder $F$ on $\{x_1>0\}$ and centre it, then for some $c_t>0$ that does not depend on $F$ we have
\begin{equation}\label{eq:cont-gap}
            0\le(F,\tau_u F)\le C_{F,t}e^{-c_t u}\qquad (u\ge1).
\end{equation}
For \eqref{eq:cont-gap}, given any real local lattice function $D$, we let $D^+=\sum_i d_i\sigma_i$ be a linear majorant where $2d_i$ is $\ge$ the flip range of $D$ at site $i$ for all $i$, so that $D^+\pm D$ are both increasing. If we apply FKG with both signs to two such functions and add in pairs, then we deduce $|\operatorname{Cov}(D,E)|\le \operatorname{Cov}(D^+,E^+)$.

For a lattice cylinder we let $d_i$ be a Lipschitz constant times the sum of $|f_k(i/R)|/s_R$, which satisfies $\sum_i d_i\le C_F b_R$. On real and imaginary parts we apply this bound, invoke \eqref{eq:pair} at distance $\ge uR$ with $b_R^2 A_R\asymp 1$, and pass to $\mathbb P_t$ for \eqref{eq:cont-gap}. Centred Lipschitz cylinders are dense in $\Omega^\perp$ (in the OS norm) by ordinary $L^2$ approximation. By \eqref{eq:cont-gap} their spectral measures carry no mass below $c_t$. Hence $\Omega$ is simple and $H_t$ has a positive gap.

For any smooth compact $f\ge 0$ supported in $\{0<x_1<1\}$ that is not identically zero, we sum \eqref{eq:pair} over both coefficient sets, whose masses are asymptotic to $b_R\int f$. A centred linear smear therefore satisfies $(F,\tau_u F)\ge c_{f,t}e^{-C_tu}$ for $u\ge 1$. Hence $\Omega^\perp$ is nonzero and $\mathfrak m(t)=\inf\operatorname{spec}(H_t|_{\Omega^\perp})$ is finite. From \eqref{eq:cont-dil} we obtain a unitary map between the two Hilbert spaces that preserves $\Omega$ and intertwines $\tau_u$ at $b^{y_h}t$ with $\tau_{bu}$ at $t$. Thus $\mathfrak m(b^{y_h}t)=b\mathfrak m(t)$, and by spin reversal we obtain the gap law of Theorem~\ref{thm:field} and finish its proof.

\section{Convergence of the mass in magnetic units}\label{sec:masstransfer}

Throughout this section we fix $t\ne 0$, put $h=t/s_R$, and write $m_*=\mathfrak m(t)$ for the gap above $\Omega$ of $H_t$. By spin reversal we may suppose $t>0$. For separations we use Euclidean norm $\|x\|_2$, yet we keep lattice cubes $Q_a$ for local tests.

\begin{proposition}\label{prop:masstransfer}
Let $\mu_R=m_{\rm lat}(t/s_R)$ as in \eqref{eq:mlat}.
Then $R\mu_R\to m_*$. In fact, for every $0<\nu<m_*$, for all
sufficiently large $R$,
\begin{equation}\label{eq:sharpdecay}
 K_h(x)\le C_{\nu,t} A_R \exp(-\nu\|x\|_2/R)
 \qquad (\|x\|_2\ge R).
\end{equation}
Thus the same limit holds for $R$ times the supremum of exponential
decay rates valid in every direction with a finite prefactor.
\end{proposition}

Convergence at fixed rescaled distances could miss a slower exponential tail whose amplitude tends to $0$ as $R\to\infty$. Here we rule out such a tail. First we prove $\limsup R\mu_R \le m_*$ in Subsection~6.1, then we lift continuum decay of block averages to fixed-distance bounds for pinning a whole cube in Subsection~6.2, and in Subsection~6.3 we carry those bounds across two separating shells (Figure~\ref{fig:twoshell}).

\subsection{The upper bound on the lattice mass}

For $\limsup R\mu_R\le m_*$ we take a bounded real Lipschitz function $F$ of finitely many smooth compact spin smears in $\{x_1>0\}$. Here we let $F_R$ be its lattice version centred under $\mathbb{P}_h$, and we set
\[
 a_R(n)=\mathbb E_h[(\theta F_R)\,\tau_n F_R],
 \qquad n\ge 0,
\]
where $\theta$ reflects $x_1$ across $0$ and $\tau_n$ translates supports by $ne_1$. From site and bond reflection positivity we get $a_R(n)\ge 0$ with $a_R(n)^2\le a_R(n-1)a_R(n+1)$ for all $n\ge 1$, where log convexity follows when we apply Cauchy--Schwarz across $x_1=(n-1)/2$ to $\theta F_R$ and its translate one step farther into the past.

At any fixed $R$, the covariance $|C_h(D,E)|$ of two local functions is $\le$ the sum of $K_h(x-y)$ weighted by products of their single-spin Lipschitz constants. Indeed, we add and subtract both functions from their linear majorants with those coefficients so that both sums are increasing, and we then add pairs of FKG bounds. For two sites at time lag $j$ and arbitrary transverse displacement, we apply reflection Cauchy--Schwarz at their time midpoint and get covariance $\le K_h(je_1)$. Since supports are finite at fixed $R$, we have $\limsup_{n\to\infty}a_R(n)^{1/n}\le e^{-\mu_R}$. By log convexity we therefore obtain
\[
 a_R(n)\le a_R(0)e^{-n\mu_R},
\]
and adjacent inequalities show that this bound holds even if some $a_R(n)$ vanishes.

In the scaling limit we let $n$ be $\lfloor uR\rfloor$ along a subsequence that realizes $\limsup R\mu_R$. Since rounding alters the test functions by $o(1)$ in smooth compact support norms, by \eqref{eq:maglocalvar} with \eqref{eq:mag} it alters the smears by $o(1)$ in $L^2$. From $X_R\to\Phi_t$ we therefore obtain a continuum semigroup bound on the centred vector $[F-\mathbb E_t F]$ whose decay rate is $\limsup R\mu_R$. Since complex linear spans of such real vectors are dense in $\Omega^\perp$, we conclude from spectral theory that $\limsup R\mu_R\le m_*$.

\subsection{From spin averages to constant assignments}

In this subsection we climb a two-step ladder from smooth block covariances $J_R(z)$ to mixed average-versus-pin ranges $U_R(z)$, and from there to pin-versus-pin ranges $V_R(z)$ at $\|z\|_2 \ge rR$. By applying Lemma~\ref{lem:maglocal} twice we turn the continuum decay $e^{-m_* r}$ into uniform control on constant-spin indicators.

For a small fixed $\lambda>0$ that we choose shortly, we put $a=\lfloor\lambda R\rfloor$ and abbreviate $Z_z=Z_{Q_a(z)}$ in the notation of Section~\ref{sec:magmix}. For $e=\pm 1$ we define the two increasing functions
\[
 W_z^e=\frac{e\,\mathbf 1_{\{\sigma\equiv e\text{ on }Q_a(z)\}}}
                 {\mathbb P_h(\sigma\equiv e\text{ on }Q_a(z))},
\]
and at separated centres we set
\[
 \begin{aligned}
 J_R(z)&=C_h(Z_0,Z_z),\\
 U_R(z)&=D_h(Z_0,Q_a(z)),\\
 V_R(z)&=\max_e D_h(W_0^e,Q_a(z)).
 \end{aligned}
\]
Whenever $\|z\|_2\ge 10a$, all three quantities are uniformly bounded by \cite[Corollary 14.7]{CFT}, since $\mathbb E_h|W_0^e|=1$ and $\mathbb E_h|Z_0|\le C$ by \eqref{eq:maglocalvar} and \eqref{eq:mag}.

For every fixed $r\ge 1$, provided $\lambda$ is small enough, we claim that
\begin{equation}\label{eq:masssmooth}
 \limsup_{R\to\infty}\sup_{\|z\|_2\ge rR} J_R(z)
       \le C_\lambda e^{-m_* r},
\end{equation}
where the constant $C_\lambda$ does not depend on $r$. Since our spin covariances are nonnegative, we majorize the coefficients of $Z_0$ by those of $C_\lambda X_R(f)$, where $f\ge 0$ is a fixed smooth radial cutoff that equals $1$ on $B(0,1)$ and $0$ outside $B(0,2)$ (here $s_R/(|Q_a|\sqrt{A_a})\le C_\lambda$). For $Z_z$ we use the translate $f(\cdot-z/R)$. Along any sequence with $z/R\to v$, we get convergence of $C_h(X_R(f),X_R(f(\cdot-z/R)))$ by Subsection~6.1. In $\mathbb R^3$ we rotate $v$ onto $e_1$. When $\|v\|_2>6$ we translate the centred test to $x_1=3$, where we bound its covariance above by a fixed squared norm times $\exp(-m_*(\|v\|_2-6))$. Bounded values of $\|v\|_2$ cost a constant factor, and for sequences with $\|z\|_2/R\to\infty$ we sum \eqref{eq:pair} and use $b_R^2 A_R\asymp 1$ to see that they tend to $0$. Thus we have proved \eqref{eq:masssmooth}.

For any increasing $F$ supported off $Q_{5Ha}(z)$, we reveal the shell at radius $3Ha$ in patches of radius $a$ and get, just as in \eqref{eq:magtranslate},
\[
 D_h(F,Q_{Ha}(z))\le C_H
 \max_{\|w-z\|_2\le B_0 a} D_h(F,Q_a(w)),\qquad B_0=6H.
\]
In Lemma~\ref{lem:maglocal} we choose $\vartheta>0$ with $\vartheta C_H\le 1/4$ (with $M_\vartheta\ge 1$), and then we pick $\lambda\le\kappa$ small enough that $10 B_0\lambda<1$ and $\exp(m_*B_0\lambda)<2$. For every $\|z\|_2\ge R$, Lemma~\ref{lem:maglocal} gives us
\[
 \begin{aligned}
 U_R(z)&\le \tfrac14\sup_{\|w-z\|_2\le B_0 a}U_R(w)+M_\vartheta J_R(z),\\
 V_R(z)&\le \tfrac14\sup_{\|w-z\|_2\le B_0 a}V_R(w)+M_\vartheta U_R(z),
 \end{aligned}
\]
where in the second inequality we bound $C_h(W_0^e,Z_z)$ above by the range of $\mathbb E_h[Z_z\mid\sigma_{Q_a(0)}]$, which equals $U_R(z)$ by translation and reflection.

For $r\ge 1/2$ we define
\[
 P_*(r)=\limsup_{R\to\infty}\sup_{\|z\|_2\ge rR}
       \max\{V_R(z),4M_\vartheta U_R(z)\},
\]
which is uniformly bounded by what we proved on $\|z\|_2\ge 10a$. Both terms bounding $V_R$ contribute $\le \tfrac14 P_*(r-B_0\lambda)$, and for $4M_\vartheta U_R$ the extra term is $4M_\vartheta^2 J_R$. By \eqref{eq:masssmooth} we therefore obtain
\[
 P_*(r)\le \tfrac12 P_*(r-B_0\lambda)+C_\lambda e^{-m_*r}\qquad (r\ge 1).
\]
Multiplying by $e^{m_*r}$ and iterating down to $r<1$, we deduce $P_*(r)\le C_\lambda e^{-m_*r}$. For every fixed $r\ge 1$ and all sufficiently large $R$ depending on $r$, we therefore get
\begin{equation}\label{eq:masspin}
 \sup_{\|z\|_2\ge rR} V_R(z)\le 2C_\lambda e^{-m_*r}.
\end{equation}

\subsection{Propagation over two shells}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_two_shell_transfer.pdf}
\caption{Two-shell transfer in Section~\ref{sec:masstransfer} (Proposition~\ref{prop:masstransfer}). On the inner Euclidean shell $S_1$ ($\ell_1 = rR$) we use our homogeneous decay bound $V_R(z) \le 2C_\lambda e^{-m_* r}$ to control $D_h(F,Q_a)$ in terms of $D_h(F,E)$. On the outer shell $S_2$ ($\ell_2 = (1+\rho)rR$) we swap the roles of the two martingale increments via \cite[Corollary 14.7]{CFT} so that our contraction iterates to arbitrary distances.}
\label{fig:twoshell}
\end{figure}

For any $0<\nu<m_*$ we pick $0<\rho<1/4$ with $\nu(1+2\rho)<m_*$. For a large fixed $r$ we let $S_1,S_2$ be the two lattice shells
\[
 S_j=\{z:\ell_j\le\|z\|_2<\ell_j+1\},\qquad
 \ell_1=rR,\qquad \ell_2=(1+\rho)rR ,
\]
both of which separate by nearest-neighbour geometry. If we intersect them with disjoint grid cubes of side $a$, then we split both shells into patches so that every patch lies in a cube $Q_a(z)$ centred on it, with $\le C_\lambda r^3$ patches on either shell for all large $R$.

For an increasing function $F$ supported at $\|x\|_2\ge 2rR$, we let $E$ be $\{z:\|z\|_2<\ell_1+1\}$ and reveal the patches of $S_1$ for $C_h(F,W_0^e)$. On every patch the step of $F$ is $\le D_h(F,E)$. Yet for $W_0^e$ we use its \emph{mean} absolute step, which by \eqref{eq:magpins} is $\le$ its unconditional range on that patch and hence is $\le V_R(z)$. If we sum over $S_1$ and apply \eqref{eq:masspin} to $e=\pm 1$, then we get
\[
 D_h(F,Q_a)\le C_\lambda r^3 e^{-m_* r}D_h(F,E).
\]
On the outer shell $S_2$ we swap the roles of our two bounds. Here we test with the normalized indicators of constant spins on $E$, whose conditional means on any subset of $S_2$ are $\le C_\rho$ by \cite[Corollary 14.7]{CFT} since $\operatorname{diam}(E)/\operatorname{dist}(E,S_2)$ depends only on $\rho$. If we apply \eqref{eq:magpins} to the steps of $F$, then we obtain
\[
 D_h(F,E)\le C_{\lambda,\rho} r^3
                     \max_{z\in S_2}D_h(F,Q_a(z)).
\]
On $S_1$ we need no conditional version of \eqref{eq:masspin}, which is essential since we proved \eqref{eq:masspin} in $\mathbb P_h$ with no extra pins.

For the induction step we choose $r$ so large that $C_{\lambda,\rho} r^6 e^{-m_* r}\le e^{-\nu(1+2\rho)r}$, and then $R$ large enough for this fixed $r$. At any translated centre $w$ we then have $D_h(F,Q_a(w))\le e^{-\nu(1+2\rho)r}\max_{z\in w+S_2}D_h(F,Q_a(z))$, with displacement $\le (1+2\rho)rR$. For $F=\sigma_x$ and any centre $z$ with $\|z-x\|_2\ge 2rR$, we iterate and stop after
\[
 k=\left\lfloor\frac{\|z-x\|_2-2rR}{(1+2\rho)rR}\right\rfloor
\]
steps. By \cite[Corollary 14.7]{CFT} applied from $\{x\}$ the final ranges are $\le C_\lambda\sqrt{A_R}$, hence we obtain
\[
 D_h(\sigma_x,Q_a(z))\le C_{\nu,t}\sqrt{A_R}
             \exp(-\nu\|z-x\|_2/R).
\]
For the second $\sqrt{A_R}$ factor when $\|x\|_2\ge 4rR$, we apply \eqref{eq:magshell} at $0$ with $V=\{0\}$, $L=a$, and $d=\lfloor a/16\rfloor$. There are $O(1)$ patches, whose enlargements to radius $a$ obey the bound we just proved for $D_h(\sigma_x, Q_a(z))$. Since $A_a\asymp_\lambda A_R$, we deduce $D_h(\sigma_x,\{0\})\le C_{\nu,t} A_R e^{-\nu\|x\|_2/R}$, where $K_h(x)$ is $\le D_h(\sigma_x,\{0\})$. On the remaining range $R\le\|x\|_2\le 4rR$ we enlarge $C_{\nu,t}$ via \eqref{eq:pair}, which establishes \eqref{eq:sharpdecay} with $\liminf R\mu_R\ge m_*$. Since the supremum of all-direction decay rates is $\le \mu_R$ and, multiplied by $R$, obeys this same lower bound, we have proved Proposition~\ref{prop:masstransfer}.
\section{Thermodynamic response and Lee--Yang zeros}
\label{sec:response}

\subsection{Magnetization}
For any smooth compactly supported test $f$ with $\int f = 1$ we have
\[
 \mathbb E_{t/s_R} X_R(f)
    = b_R m(t/s_R) R^{-3}\sum_z f(z/R),
\]
where the normalized Riemann sum $R^{-3}\sum_z f(z/R)$ tends to $1$ as $R\to\infty$. By Theorem~\ref{thm:field} and \eqref{eq:mag} the limit $M=\lim b_R m(1/s_R)$ exists and is finite and positive. For any $t>0$ we pick $R'$ such that $s_{R'}=s_R/t$. Since $s_R$ is monotone, it follows from \eqref{eq:rv} that $R'/R\to t^{-1/y_h}$ and $b_R/b_{R'}\to t^p$, hence we obtain $b_R m(t/s_R)\to Mt^p$ and $m(th)/m(h)\to t^p$ as $h\downarrow 0$.

On free cubes $\Lambda$ we define $P_\Lambda(h)=|\Lambda|^{-1}\log Z_\Lambda(h)$. If we tile a large cube by cubes of side $n$, every edge we remove changes $\log Z_\Lambda$ by $\le \beta_c$, and the leftover boundary sites take a vanishing fraction at fixed $n$. Thus $P_\Lambda(h)$ varies by $\le C/n$ in the large-volume limit, hence $P(h)$ exists. At any real $h$ we have $P'_\Lambda(h)\to m(h)$ since $\mathbb P_h$ is unique and boundary shells carry a vanishing share of sites, and $m(h)$ is continuous in $h$ by local compactness and uniqueness. When we integrate we obtain $P'=m$, and by \eqref{eq:mag} and dominated convergence we integrate in $t$ to obtain our pressure limit in \eqref{eq:eos}.

\subsection{The transform}
Here we include the finite Lee--Yang proof~\cite{LY} via Asano contraction~\cite{Asano} so that all multiplicities and constants stay explicit. After we factor out $e^{|\Lambda|h}$, $Z_\Lambda(h)$ is a polynomial of degree $|\Lambda|$ in $w=e^{-2h}$ with positive coefficients which is reciprocal by spin reversal, and we claim that every zero satisfies $|w|=1$. For the proof we assign a separate variable to both ends of every edge and start from $\prod (1+\varrho(u+v)+uv)$, where $\varrho=e^{-2\beta_c}$, up to constants. None of these factors vanishes on $\{|u|<1,|v|<1\}$, since $|1+\varrho u|^2-|\varrho+u|^2=(1-\varrho^2)(1-|u|^2)>0$.

At any site carrying two variables we contract $A+Bu+Cv+Duv$ to $A+Dw'$. When all other variables are fixed in $\{|z|<1\}$, the diagonal quadratic $A+(B+C)z+Dz^2$ has no zero there, hence $A\ne 0$ with $|D|\le |A|$ by its root product (trivially if $D=0$). Thus this contraction has no zero in $\{|z|<1\}$. If we repeat it at every site, then we keep the exact terms that select all or none of the incident ends, and isolated vertices contribute $1+w$. When we set all remaining variables equal to $w$ we recover the partition polynomial, so by reciprocity every root lies on $\{|w|=1\}$.

In a finite free box we let $\mu_\Lambda$ be the probability measure that assigns mass $1/|\Lambda|$ (with multiplicity) to every $x_j=\sin^2\theta_j$, where the roots are $e^{-2i\theta_j}$ with $\theta_j$ modulo $\pi$. If we take absolute values for real $h$, then under $\mu_\Lambda$ we obtain
\[
 P_\Lambda(h)-P_\Lambda(0)=
 \tfrac12\int\log(1+\sinh^2(h)/x)\,d\mu_\Lambda(x).
\]
At $h>0$ we differentiate first and pass to $|\Lambda|\to\infty$ afterwards, so that any weak limit $\mu$ on $[0,1]$ satisfies
\begin{equation}\label{eq:st}
 \int\frac{d\mu(x)}{v+x}
     =\frac{m(h)}{\sinh h\cosh h},\qquad v=\sinh^2 h>0.
\end{equation}
Since these Stieltjes values determine $\mu$ uniquely (for instance by expanding at $\infty$ and polynomial approximation), the thermodynamic measure $\mu$ exists, and we never need any limit through $\log(1/x)$ at $x=0$.

\subsection{Scaling of the measure and all derivatives}
Let $\nu_R$ be $R^3$ times the pushforward of $\mu$ under $x\mapsto s_R^2x$. For $z>0$ we put $t_R=s_R\operatorname{arsinh}(\sqrt z/s_R)$, and from \eqref{eq:st} we get
\begin{equation}\label{eq:scaledst}
 \mathcal{S}_R(z)=\int_0^\infty\frac{d\nu_R(x)}{z+x}
       =\frac{b_R m(t_R/s_R)}{\sqrt{z}\sqrt{1+z/s_R^2}}
       \ \longrightarrow\ M z^{\alpha-1},
\end{equation}
since $t_R\to\sqrt z$ and monotonicity sandwiches $m(t_R/s_R)$. On $[0,\infty]$ we work with finite measures $d\lambda_R=(1+x)^{-1}d\nu_R$, whose total masses are bounded by \eqref{eq:scaledst} at $z=1$. Integrals of $(1+x)/(z+x)$ (equal to $1$ at $\infty$) uniquely determine any weak limit, since under $u=1/(1+x)$ they become $1/(1+(z-1)u)$ and expanding at $z=1$ recovers every moment. By the beta integral we identify this limit as
\[
 d\lambda(x)=\frac{M\sin(\pi\alpha)}{\pi}
                    \frac{x^{\alpha-1}}{1+x}\,dx,\qquad
 \lambda(\{\infty\})=0 .
\]
Since $\lambda$ has no atoms, when we restrict it to $[0,u]$ we get Theorem~\ref{thm:response}'s counting law. Equivalently, $R^3$ times the mass of angles within $l/s_R$ of $0\bmod\pi$ tends to $M\sin(\pi\alpha)l^{2\alpha}/(\pi\alpha)$ for every $l>0$.

By the same weak limit we get local uniform convergence of $\mathcal{S}_R$ on $\mathbb C\setminus(-\infty,0]$, since bounded continuous kernels against $\lambda_R$ vary continuously in the uniform norm on compact subsets of $\mathbb C\setminus(-\infty,0]$. For real $t>0$ we write
\[
 b_R m(t/s_R)=s_R\sinh(t/s_R)\cosh(t/s_R)
                   \mathcal{S}_R\big(s_R^2\sinh^2(t/s_R)\big).
\]
Its right side extends holomorphically to a neighbourhood of any compact interval in $(0,\infty)$ for all large $R$ with local uniform limit $Mt^p$. By Cauchy's formula every derivative converges. Hence for every $j\ge 1$ we have
\[
 \lim_{h\downarrow0}\frac{h^j m^{(j)}(h)}{m(h)}
      =p(p-1)\cdots(p-j+1).
\]

At fixed $h>0$, the same check on \eqref{eq:st} shows that $m^{(j)}(h)$ are thermodynamic limits of free-box derivatives. To identify $m'(h)$ with $\sum_x K_h(x)$, we start in $\mathbb P_h$ and raise the field from $h$ to $h+\epsilon$ on $Q_n$. By GHS we see that $\mathbb E[\sigma_0]$ rises by $\le \epsilon\sum_{Q_n} K_h(x)$, and as $n\to\infty$ it tends to $m(h+\epsilon)$ since Gibbs states are unique. Conversely, for fixed $n$ we bound this rise above by $m(h+\epsilon)-m(h)$ by monotonicity. Dividing by $\epsilon$, sending $\epsilon\downarrow 0$, and then sending $n\to\infty$, we establish $m'(h)=\sum_x K_h(x)$ and finish Theorem~\ref{thm:response}.

\subsection{Amplitude ratios}
From $K_h$ we read off two natural length scales, namely $\xi_{\rm exp}=1/m_{\rm lat}$ and
\[
 \xi_2(h)^2=\frac{\sum_x |x|^2 K_h(x)}{6\sum_x K_h(x)} ,
\]
where $|x|$ is Euclidean length. Both lengths are of order $R$, and their limit ratio is fixed by $\Phi_1$.

\begin{corollary}\label{cor:amplitudes}
Let $\Gamma$ be the translation-reduced covariance measure of
$\Phi_1$, so that the covariance on $f,g$ is
$\int\int f(u)g(u+v)\,du\,d\Gamma(v)$. Then $\int d\Gamma=Mp$ and
\[
 \lim_{h\downarrow0} h m(h)\xi_{\rm exp}(h)^3
   =\frac M{\mathfrak m(1)^3},
 \qquad
 \lim_{h\downarrow0}\frac{\xi_2(h)}{\xi_{\rm exp}(h)}
   =\mathfrak m(1)\left(\frac{\int |v|^2\,d\Gamma(v)}{6Mp}\right)^{1/2}
   \in(0,\infty).
\]
\end{corollary}
\begin{proof}
For $h=1/s_R$, we read off the first limit directly from $b_Rs_R=R^3$ and Proposition~\ref{prop:masstransfer}. For the second limit we introduce
\[
 \Gamma_R=\frac{b_R^2}{R^3}\sum_x K_h(x)\,\delta_{x/R},
\]
whose total mass is $b_R m'(h)/s_R\to Mp$. By \eqref{eq:pair} and $b_R^2 A_R\asymp 1$, the mass $\Gamma_R(\{j\le |v|<j+1\})$ is $\le C(j+1)^3e^{-cj}$ for every integer $j\ge 2$. Subsequential limits therefore exist, all polynomial moments converge along them, and \eqref{eq:pair} on $2\le |v|\le 3$ ensures that $\int |v|^2\,d\Gamma > 0$. For smooth compact $f,g$, we write $\operatorname{Cov}_h(X_R(f),X_R(g))$ as the integral against $\Gamma_R$ of $R^{-3}\sum_z f(z/R)g(z/R+v)$, which converges uniformly in $v$ to $\int f(u)g(u+v)\,du$ by Riemann sums. By Theorem~\ref{thm:field} we identify every subsequential limit with $\Gamma$, which is unique when we send $f$ along an approximate identity, and from the definition of $\xi_2$ we deduce the second limit.
\end{proof}

\section{Point correlations and susceptibility sum rules}\label{sec:pointlimits}

Throughout this section we fix $t>0$ and set $h=t/s_R$. Constants in this section may depend on $t$. For $n\ge 2$ we put
\[
 U_{R,n}(x_1,\ldots,x_n)=
 b_R^n\operatorname{cum}_h(\sigma_{\lfloor R x_1\rfloor},\ldots,
                                      \sigma_{\lfloor R x_n\rfloor})
\]
with coordinatewise integer parts, and we write $U_n^t$ for the connected $n$-point function of $\Phi_t$.

\begin{proposition}\label{prop:pointlimits}
The functions $U_{R,n}$ converge locally uniformly on distinct
points to a continuous density of $U_n^t$, with no additional
distribution supported on coincidences. For some $c_{n,t}>0$,
convergence with $x_1=0$ also holds in $L^1$ in the remaining
variables with weight $\exp(c_{n,t}\max_i |x_i|)$. In particular
\begin{equation}\label{eq:magpoint}
 \int_{(\mathbb R^3)^{n-1}} U_n^t(0,x_2,\ldots,x_n)\,dx_2\cdots dx_n
       =\frac{d^{n-1}}{dt^{n-1}}(M t^p).
\end{equation}
\end{proposition}

In Appendix~\ref{app:pointlimits} we give the full proof of Proposition~\ref{prop:pointlimits}. There we couple all spins to a ghost spin so that a zero-field Wick sum bounds lattice moments uniformly near collisions. Axial and diagonal transfer matrices then give us local equicontinuity on distinct tuples, which we extend across coordinate ties by induction with the identity theorem. If a separating gap splits a tuple, then reflection Cauchy--Schwarz gives uniform exponential decay of $U_{R,n}$ in the diameter, and analyticity in a complex field on finite cubes lets us equate $\int U_{R,n}(0,\cdot)$ with $\partial_t^{n-1}[b_R m(t/s_R)]$.

\begin{corollary}\label{cor:strictlength}
The limiting ratio $\xi_2/\xi_{\rm exp}$ in
Corollary~\ref{cor:amplitudes} is strictly less than one.
\end{corollary}
\begin{proof}
For $m_*=\mathfrak m(1)$ we let $g_*(|x|)$ be the radial density of $\Gamma$. By Proposition~\ref{prop:pointlimits}, \eqref{eq:pair} and \eqref{eq:scales}, $g_*$ is continuous on $(0,\infty)$, is bounded above by an exponential at $\infty$, and satisfies
\[
 c r^{-1-\varepsilon}\le g_*(r)\le C r^{-3/2+\zeta}
 \qquad(0<r\le1).
\]
Its time marginal has the even continuous density $k(s)=2\pi\int_{|s|}^\infty r g_*(r)\,dr$. We claim that $k(s+u)\le e^{-m_* u}k(s)$ for all $s>0$ and $u\ge 0$. For this bound we take a centred linear test formed by a smooth unit-mass time bump near $s/2$ times $L^{-1}f(\cdot/L)$, where $f$ is smooth and compactly supported with $\|f\|_{L^2(\mathbb R^2)}=1$. We pair its reflected copy with its time translate by $u$, so our spectral bound gives the corresponding exponential decay inequality before both limits (with squared norm at $u=0$). As $L\to\infty$ the autocorrelation of $L^{-1}f(\cdot/L)$ tends to $1$ at every fixed translation and is bounded in modulus by $1$. We therefore apply dominated convergence and shrink our time bump.

Hence $e^{m_*s}k(s)$ is nonincreasing on $(0,\infty)$. It cannot be constant, since $k(0)-k(s)\ge c s^{1-\varepsilon}$ for small $s$. Indeed, if $e^{m_* s}k(s)$ were constant on $(0, s_0]$, then $k(0)-k(s) = k(0)(1 - e^{-m_* s}) \le k(0) m_* s$, which contradicts $k(0)-k(s) \ge c s^{1-\varepsilon}$ as $s \downarrow 0$ since $\varepsilon < \tfrac12 < 1$. If we weight an exponential law of rate $m_*$ by this nonconstant decreasing factor and renormalize it, then its second moment drops strictly since it has strict negative covariance with $s^2$ (as we see from two independent draws). By rotation invariance we deduce
\[
 \frac{\int |x|^2\,d\Gamma(x)}{3Mp}
 =\frac{\int_0^\infty s^2 k(s)\,ds}{\int_0^\infty k(s)\,ds}
 <\frac{2}{m_*^2},
\]
which proves Corollary~\ref{cor:strictlength}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Combined with~\cite{CGN2,CJN,JK} in $d=2$ and~\cite{Panis} in $d \ge 4$, our theorems fix $\nu_h$ for critical Ising ferromagnets in every dimension $d \ge 2$. In Sections~\ref{sec:magmix}--\ref{sec:pointlimits} we go further in $d=3$. For every $t\ne 0$ we construct the unique massive field $\Phi_t$ which is reflection positive and not Gaussian, we prove $R m_{\mathrm{lat}}(t/s_R) \to \mathfrak{m}(t)$, we establish $\delta = (3-\Delta)/\Delta$ with all derivatives and near-origin scaling for $\mu$, and we prove $\lim_{h\downarrow 0} \xi_2(h)/\xi_{\mathrm{exp}}(h) < 1$.

Here we take $\Phi$ from~\cite{CFT} as input, and our work is restricted to fixed $\beta_c$ for the nearest-neighbour ferromagnet on $\mathbb{Z}^3$. We neither resolve the spectrum above $\mathfrak{m}(t)$ nor vary $\beta$, and four open questions remain.

\begin{openquestion}[Isolated one-particle spectrum and bound states]
Does the Osterwalder--Schrader Hamiltonian $H_t$ of $\Phi_t$ ($t \neq 0$) have an isolated simple eigenvalue at $\mathfrak{m}(t)$ corresponding to a stable particle, and does it admit secondary bound states below the two-particle threshold $2\mathfrak{m}(t)$, as in Zamolodchikov's two-dimensional $E_8$ spectrum~\cite{Zam}?
\end{openquestion}

\begin{openquestion}[Joint thermal and magnetic scaling plane]
Can the scaling limit, uniform mixing bounds, and mass gap be extended to the full near-critical $(\beta - \beta_c, h)$ plane, yielding a rigorous crossover scaling form linking the magnetic exponent $\nu_h = 1/(3-\Delta)$ at $\beta = \beta_c$ to the thermal correlation-length exponent at $h = 0$?
\end{openquestion}

\begin{openquestion}[Universal amplitude ratios and pointwise cumulant signs]
Can one establish quantitative two-sided bounds on the universal amplitude ratios $M/\mathfrak{m}(1)^3$ and $\lim_{h\downarrow 0}\xi_2(h)/\xi_{\mathrm{exp}}(h) \in (0,1)$ from Corollaries~\ref{cor:amplitudes} and~\ref{cor:strictlength}, and determine the pointwise signs of the connected $n$-point functions $U_n^t(x_1,\dots,x_n)$ for $n \ge 4$ (for $n = 3$, $U_3^t \le 0$ pointwise at $t > 0$ follows from the GHS inequality~\cite{GHS})?
\end{openquestion}

\begin{openquestion}[Universality across short-range three-dimensional ferromagnets]
Do the massive scaling limit $\Phi_t$, the gap law $\mathfrak{m}(t) = |t|^{1/(3-\Delta)}\mathfrak{m}(1)$, and the universal amplitude ratios persist for finite-range ferromagnetic Ising interactions and lattice $\varphi^4_3$ models in the three-dimensional Ising universality class?
\end{openquestion}

\appendix
\section{Proof of Proposition~\ref{prop:pointlimits}}\label{app:pointlimits}

\begin{proof}[Proof of Proposition~\ref{prop:pointlimits}]
For uniform bounds near collisions, given any list $I$ we let $S_R(I)$ be $\mathbb E_h\prod_{i\in I} b_R\sigma_{\lfloor R x_i\rfloor}$. We also let $\mathcal W_R(I)$ be the sum over all disjoint pairings of subsets of $I$ of products of
\[
 w_R(x_i-x_j)=1+(|x_i-x_j|+R^{-1})^{-3/2+\zeta}
\]
over the chosen pairs (with the empty product equal to $1$). Whenever $|I|\le 2n$, we claim that $0\le S_R(I)\le C_n\mathcal W_R(I)$.

In a finite free box at $h=0$ we couple every spin $\sigma_x$ to one ghost spin $\sigma_*$ with coupling $h$, so conditioning $\sigma_*=+1$ recovers the field $h$. An even moment does not change on this zero-field graph, yet an odd moment requires one extra factor $\sigma_*$. On this finite graph we apply \cite[\S 2.1.2 and (2.13)]{CFT} and iterate it (Wick domination; see also~\cite{Newman}), after which we pass to $\mathbb Z^3$. By \eqref{eq:mag}, \eqref{eq:scales} and $K_h\le G$, every ordinary pair $\mathbb E_h[b_R^2\sigma_x\sigma_y]$ is $\le C w_R$, any pair with $\sigma_*$ contributes $b_R m(h)$, and a fixed constant absorbs the lattice rounding $\lfloor R x_i\rfloor$.

For local limits we adapt one-gap holomorphic interpolation from \cite[Lemma 3.2 and \S 3.4]{CFT} to $h>0$. Suppose a tuple of uniformly separated points is split by a positive gap orthogonal to a coordinate axis or to $e_i+e_j$. Here we let $v$ be that axis vector or $e_i+e_j$, translate the later group by $u v$ for $u\in R^{-1}\mathbb Z$ near $0$, and show that these grid values admit uniformly bounded holomorphic interpolations on a fixed disc about $0$.

Inside a finite-width cylinder we split the within-layer energy (including $h$) equally across both sides of every step, so the axial transfer matrix is a positive diagonal congruence of a tensor product of $(e^{\beta_c st})_{s,t=\pm 1}$. For the diagonal frame we keep finite transverse intervals in $z_i-z_j$ and the third coordinate with natural parity on slices of constant $z_i+z_j$, where successive transfers are $M$ and $M^*$. Either way, one step of $v$ gives us a positive semidefinite operator $T$ which we normalize to $\|T\|=1$. When we place Perron vectors at both ends of the infinite cylinder, we pick two parallel slices of the same parity inside the gap with fixed positive clearance on both sides and between them, and we replace $T^k$ by $T^{k+Ru}$ between those slices, where $k$ is the original step count.

On a small disc where $\operatorname{Re}(k+Ru)>0$, $T^{k+Ru}$ is a holomorphic contraction that vanishes on $\ker T$. The squared norms of the two end vectors are normalized real moments with doubled groups across their cuts. Since those doubled lists stay separated, our pairing bound shows that they are uniformly bounded (and Griffiths comparison against $\mathbb Z^3$ carries those real bounds into any cylinder). If we widen the cylinder at fixed mesh and pass to a normal limit, then we obtain a uniformly bounded holomorphic interpolation of the grid values.

At the base of our induction we treat tuples with no coordinate ties, where entries in every coordinate are distinct. Locally we express a coordinate translation of one point as the difference of translations of two successive final segments in that coordinate order, and whole-list translations do not change $S_R$. By Cauchy's estimate across every gap we therefore obtain local equicontinuity up to $O(R^{-1})$. Limits on smooth product tests and Riemann sums then make the limit unique.

To handle coordinate ties between distinct points we induct on the number of coordinate ties. For a tied pair in coordinate $i$, we pick a coordinate $j$ where the two points differ and choose a cut orthogonal to $e_i+e_j$ that separates that pair and misses all points. Along any sequence of lattice tuples tending to this configuration, our holomorphic interpolations form a normal family on a common disc. At any small $u>0$, if we translate the later group we break that tie and introduce no new tie. By induction (via grid translations tending to $u$) we deduce that all subsequential holomorphic limits agree at $u$ and hence at $0$ by the identity theorem.

Thus $S_R$ converges along every sequence, hence by a diagonal argument we obtain continuity and local uniform convergence, and moment-cumulant polynomials carry both to $U_{R,n}$. On compact sets $\mathcal W_R$ (and products on disjoint sublists) is dominated by an $L^1_{\mathrm{loc}}$ function since pairs in every term are disjoint. By dominated convergence and Theorem~\ref{thm:field} we see that this density limit holds across coincidences as well.

For large separations we put $D_x=\max_{i,j}|x_i-x_j|$. Whenever $D_x > C(n)$, some coordinate cut has gap $\ge D_x/(\sqrt3(n-1))$ before we round. For sublists $I,J$ on opposite sides of that cut we claim that
\[
 |S_R(I\cup J)-S_R(I)S_R(J)| \le C_n e^{-c_{n,t} D_x}\mathcal W_R(I)\mathcal W_R(J).
\]
To check this we choose a lattice plane on either side between $1$ and $2$ scaled units into that gap, centre both products, and reflect both in their own planes. By our doubled-list bound the squared reflection norms are $\le C_n\mathcal W_R(I)^2$ and $\le C_n\mathcal W_R(J)^2$, since any pair across a plane costs a constant factor. Across the $k$ lattice steps between both planes we pay $e^{-\mu_R k}$ with $\mu_R=m_{\rm lat}(h)$ when we apply reflection Cauchy--Schwarz at their midpoint and use $a_R(k)\le a_R(0)e^{-\mu_R k}$ from Section~\ref{sec:masstransfer}.

Here $R\mu_R$ is bounded below. If we replace every crossing moment by the product of the moments on its two sides, the cumulant vanishes by independence. If we telescope those replacements in the partition sum we deduce $|U_{R,n}|\le C_n e^{-c_{n,t}D_x}\mathcal W_R(\{1,\ldots,n\})$, and on bounded $D_x$ we adjust $C_n$. With $x_1=0$ this majorant is still uniformly integrable after we multiply it by $e^{c_{n,t}D_x/2}$, since $\int \mathcal W_R$ over a cube is bounded by a power of its side length. Thus we get weighted $L^1$ convergence.

To prove \eqref{eq:magpoint}, at fixed $h>0$ we vary the field to a complex parameter $z$ on a finite cube $Q_N$ about $0$ and keep $h$ outside $Q_N$. We claim that $\mathbb E[\sigma_0]$ is analytic and locally bounded uniformly in $N$ on $\{\operatorname{Re}z>0\}$. In a finite free box we write the partition polynomial in the origin variable $w$ as $A+Bw$, where the disk check of Section~\ref{sec:response} gives $A\ne 0$ and $|B/A|\le 1$ whenever all other variables lie in $\{|w'|<1\}$, hence $|(A-Bw)/(A+Bw)|\le (1+|w|)/(1-|w|)$ at $w=e^{-2z}$. If we pass to $\mathbb Z^3$ and then send $N\to\infty$, real uniqueness and normal families give us convergence of all derivatives at both steps. When we differentiate at $z=h$, we equate $\partial_z^{n-1}\mathbb E[\sigma_0]$ with the sum of unscaled cumulants whose first site is $0$ and whose remaining sites lie in $Q_N$, which are absolutely summable by our exponential decay bound. Thus $\int U_{R,n}(0,\cdot)$ is $b_R^n R^{-3(n-1)}m^{(n-1)}(h) = \partial_t^{n-1}[b_R m(t/s_R)]$. From Theorem~\ref{thm:response} and weighted $L^1$ convergence we then obtain \eqref{eq:magpoint}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}